\documentclass[12pt,a4paper,oneside]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,textwidth=135mm,textheight=202mm,centering,headheight=17pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage{microtype,fancyhdr,xcolor,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[unicode]{hyperref}
\definecolor{ink}{RGB}{24,45,68}
\definecolor{sea}{RGB}{3,93,91}
\definecolor{rust}{RGB}{151,66,30}
\hypersetup{pdftitle={A sharp selected-sum inequality for projective measurements of arbitrary rank},pdfauthor={},pdfsubject={Spectral bounds and compatibility of quantum measurements},pdfcreator={LaTeX},colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\M}{\mathcal M}
\newcommand{\V}{\mathcal V}
\newcommand{\D}{\mathcal D}
\newcommand{\one}{\mathbf 1}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\res}{\operatorname*{Res}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\del}{\setminus}

\title{\color{ink}\LARGE\bfseries A sharp selected-sum inequality\\ for projective measurements\\ of arbitrary rank}
\author{}\date{}
\begin{document}
\maketitle
\thispagestyle{plain}
\vspace{-15mm}
\begin{abstract}
Choose one projection from each of $k$ projective measurements with $n$ outcomes. Some choice has sum of norm at least the largest zero of $(1-\partial_t/n)^k t^n$, with no restriction on ranks. This proves the arbitrary-rank extension asked for by Designolle and Farkas after their Theorem 9. We prove a weighted inequality in finite tracial von Neumann algebras. Equality in one strictly positive direction forces all unbiased cycle identities and determines the spectral distribution of every selection at all weights.

The argument compares an averaged resolvent with a logarithmic derivative. Its variance remainder controls cycle errors in tracial $L^2$ at the square root of the norm excess. The individual outcome traces have linear error. For three outcomes and at least three settings we obtain a positive dimension-independent gap. For binary outcomes we prove linear operator-norm rounding to anticommuting generators. At equality we compute the entire region of simultaneous generalized visibilities and its white-noise counterpart. Near equality a polynomial in each selected sum gives, after normalization, joint measurements approximating all the predicted white-noise marginals. The error is uniform over the target region and independent of dimension.
\end{abstract}
\normalsize
\clearpage
\tableofcontents
\clearpage

\section{The inequality and its meaning}
Let $P_{i1},\ldots,P_{in}$ be orthogonal projections summing to the identity for each $i=1,\ldots,k$. The projections within one row are mutually orthogonal. There is no commutation requirement between rows. Set $K=[k]$, take $k,n\ge 2$, and call $s\in[n]^K$ a selection. The starting point of this paper is the following statement.

\begin{theorem}[Arbitrary ranks]\label{th:main}
On every nonzero finite-dimensional complex Hilbert space,
\begin{equation}\label{eq:main}
 \max_s\left\|\sum_{i=1}^k P_{i,s_i}\right\|
 \ \ge\ \max\{t\in\R:(1-\partial_t/n)^k t^n=0\}.
\end{equation}
Zero outcomes and unequal ranks are allowed. Equality holds exactly for algebraically $k$-fold unbiased tuples.
\end{theorem}

The polynomial on the right has degree $n$, even if the dimension on the left is much larger. The inequality answers the question following Theorem~9 of Designolle and Farkas \cite[p.~7]{df}. Their proof for rank one uses mixed characteristic polynomials. They also prove the arbitrary-rank estimate for two or three settings and for two outcomes. In all orders we will deduce the equality equations from the largest eigenvalue alone.

The bound is sharp whenever a $k$-fold unbiased tuple exists. In particular it is sharp for every pair of parameters with $k=2$ or $n=2$. We make no existence assertion for the other parameters in general. For three outcomes and $k\ge3$, Theorem~\ref{th:ternary} gives a strict improvement uniform in the dimension. For two outcomes, Theorem~\ref{th:binary} gives operator-norm rounding and two-sided estimates for the exact regions. A minimum in specified dimension can also be strictly larger than the polynomial value. We give a dimension obstruction with a quantitative gap in Section~\ref{sec:rank}.

\subsection{Why rank enters}
For rank-one measurements with no zero outcomes, the dimension is $n$. If the outcomes are uniform and independent, each random projection has expectation $I/n$. Multilinearity of the rank-one determinant update then gives
\[
 \E_s\det\left(tI-\sum_i P_{i,s_i}\right)=(1-\partial_t/n)^kt^n.
\]
This is the isotropic special case of the identity of Marcus, Spielman and Srivastava \cite{mss}. At the largest root the average vanishes. If all selected norms were smaller, every summand there would be strictly positive.

For larger ranks the determinant update has terms of order two and higher in a single projection weight. Completeness does not fix those terms. We instead remove a setting from the resolvent and look at the compression of what remains to each possible outcome of that setting. The union of the compression spectra has exactly the ambient dimension in eigenvalues, counted with multiplicity. It has a known first moment. Convexity turns this first moment into a recursive comparison, with a remainder that measures the spread of the compressions.

\subsection{Weights and cycles}
We work in a von Neumann algebra $\M$ with a faithful normal tracial state $\tau$. Write $1$ for its identity and put
\[
 \|X\|_2=\tau(X^*X)^{1/2},\qquad \|X\|=\|X\|_{\rm op}.
\]
In matrices $\tau=\tr/d$ throughout. All families of projections belong to $\M$. For a fixed selection abbreviate $P_i=P_{i,s_i}$. For $A\subseteq K$ and nonnegative weights $w$ set
\begin{align}
 S_A(w)&=\sum_{i\in A}w_iP_i,&
 L_A(w)&=\max_s\|S_A(w)\|,\\
 \mu_A^w(t)&=\prod_{i\in A}\left(1-\frac{w_i}{n}\partial_t\right)t^n,&
 \lambda_A(w)&=\max\{t:\mu_A^w(t)=0\}.
\end{align}
In a fixed direction we suppress $w$. For the full set we often suppress $K$ and write $S_s(w),L(w),\lambda(w)$. Put $W_\varnothing=1$ and define
\[
 W_B=\sum_{(j_1,\ldots,j_b)} P_{j_1}\cdots P_{j_b},
 \qquad b=|B|,
\]
where the sum runs over the orderings of $B$. Reversal shows $W_B=W_B^*$. For each $i\notin B$ define
\begin{equation}\label{eq:cycles}
 C_{i,B}=P_iW_BP_i,\qquad
 E_{i,B}=C_{i,B}-\frac{b!}{n^b}P_i .
\end{equation}
Algebraic $k$-fold unbiasedness for projective tuples means $E_{i,K\del\{i\}}=0$ for every $i$ and selection \cite[Definition~1]{df}. Averaging over one letter of $B$ replaces that letter by $1/n$ and leaves $b$ possible insertion positions. Thus these equations are equivalent to $E_{i,B}=0$ for all $i,B,s$. The first two levels read
\[
 P_iP_jP_i=P_i/n,\qquad
 P_i(P_jP_\ell+P_\ell P_j)P_i=2P_i/n^2
\]
for distinct settings. The second equation sees the real part of a product around a triangle that the first equation does not determine.

\begin{theorem}[Rigidity]\label{th:rigid}
One has $L(w)\ge\lambda(w)$ for every $w\ge0$. The following conditions are equivalent.
\begin{enumerate}
\item Equality holds for one $w$ with every coordinate positive.
\item All the cycle equations hold.
\item For every selection, $A\subseteq K$ and $v\ge0$, the distribution of $S_A(v)$ under $\tau$ is the uniform distribution on the $n$ roots of $\mu_A^v$, counted with multiplicities.
\item Equality holds for every $w\ge0$.
\end{enumerate}
Under these conditions $\tau(P_{ia})=1/n$. In matrices $d=nr$ and
\[
 \det(tI-S_A(v))=\mu_A^v(t)^r .
\]
\end{theorem}

For zero weights one obtains rigidity on the positive support if that support has at least two elements. There can be no conclusion about omitted measurements. For example one can append arbitrarily many copies of the first row to an unbiased pair while testing only that pair.

\subsection{Three quantitative conclusions}
Fix $w>0$ and write $\epsilon=L(w)-\lambda(w)$. Unless otherwise specified the constants below depend only on $k,n,w$, and we restrict to $0\le\epsilon\le1$. The set of target directions is
\[
 \Delta=\{v\in\R^k:v_i\ge0,\ \textstyle\sum_i v_i=1\}.
\]
Normalization on the target side keeps the scale fixed. No lower bound is imposed on the positive coordinates of $v$.

\begin{theorem}[Stability]\label{th:stab}
Uniformly over selections, sets and permitted indices,
\begin{align}
 \|E_{i,B}\|_2&\le C\sqrt\epsilon,&
 |\tau(P_{ia})-1/n|&\le C\epsilon, \label{eq:stab}\\
 \|\mu_A^v(S_A(v))\|_2&\le C\sqrt\epsilon&& (v\in\Delta).
 \label{eq:stab2}
\end{align}
For $v\in\Delta$ and every polynomial $p$,
\begin{equation}\label{eq:mom}
 \left|\E_s\tau p(S_A(v))-\frac1n\sum_{\mu_A^v(x)=0}p(x)\right|
 \le C\epsilon\max_{|z|=3}|p(z)|.
\end{equation}
The roots in this formula are counted with multiplicities.
\end{theorem}

The third conclusion concerns compatibility. A parent is a family $G_s\ge0$ in $\M$ summing to $1$. Its marginals are $M_{ia}=\sum_{s:s_i=a}G_s$. Write $\V$ for the set of generalized visibilities $u\in[0,1]^k$ admitting a parent with $M_{ia}\ge u_iP_{ia}$ for all $i,a$. The white-noise region $\D$ consists of $d\in[0,1]^k$ admitting the exact marginals
\begin{equation}\label{eq:white}
 B_{ia}(d)=d_iP_{ia}+(1-d_i)1/n .
\end{equation}
Define $a(d)_i=(1+(n-1)d_i)/n$ and the two sets
\begin{align}
 V_*&=\{u\in[0,1]^k:\ v\cdot u\le\lambda(v)\ \ (v\in\Delta)\},\\
 D_*&=\{d\in[0,1]^k:\ a(d)\in V_*\}.
\end{align}
These definitions use only $k,n$.

\begin{theorem}[Joint measurements]\label{th:parent}
At equality in one positive direction, $\V=V_*$ and $\D=D_*$. For $v\in\Delta$ a parent attaining $u=\nabla\lambda(v)$ is
\begin{equation}\label{eq:top}
 G_s=n^{1-k}\one_{\{\lambda(v)\}}(S_s(v)).
\end{equation}
Its marginals are \eqref{eq:white} with $a(d)=u$. For strictly positive $v$ this is the unique maximizing visibility vector.

For the general excess $\epsilon$ of Theorem~\ref{th:stab}, every $u\in\V$ satisfies $\dist(u,V_*)\le C\sqrt\epsilon$ in Euclidean norm. For every $d\in D_*$ there is a parent satisfying
\begin{equation}\label{eq:approx}
 \max_{i,a}\|M_{ia}-B_{ia}(d)\|_2\le C\sqrt\epsilon .
\end{equation}
\end{theorem}

In \eqref{eq:approx} the parent is positive and normalized exactly. The approximation concerns its marginals. A small error in tracial norm can be large on a small subspace, so we do not infer a corresponding lower inclusion for the exact compatibility regions.

\subsection{Organization}
Sections~\ref{sec:roots}--\ref{sec:jensen} prove the bound. Sections~\ref{sec:down}--\ref{sec:rank} extract cycles and traces. The change of weights in Section~\ref{sec:circle} completes rigidity and stability. The remaining argument first produces exact marginal identities for a family of possibly indefinite operators and then uses the norm hypothesis to obtain positive parents. This separation makes it possible to treat parameters at which existence of unbiased measurements is unknown.

\section{Context and prior results}
\subsection{Unbiasedness and the rank question}
The classical condition for two orthonormal bases asks that every squared overlap equal $1/n$. This condition plays a role in the state determination problem of Wootters and Fields \cite{wf}. Durt, Englert, Bengtsson and Życzkowski \cite{durt} survey the basis theory. McNulty and Weigert \cite{mw} discuss the special difficulties of composite dimensions. Even a family of pairwise unbiased bases need not satisfy the three-letter equations in \eqref{eq:cycles}.

Farkas \cite{farkas} introduced higher unbiasedness for bases. At higher rank the two-setting compression condition arose in the study of Bell experiments \cite{tav} and was developed in connection with Hadamard matrices and coding in \cite{fkn}. It retains the action on the entire outcome subspace. For a distinct operational test of unbiased bases in a prepare-and-measure setting see \cite{fk}. There is another notion of mutually unbiased measurements due to Kalev and Gour \cite{kg}, formulated using Hilbert--Schmidt inner products of effects. In this paper unbiasedness always refers to the operator equations. Taking their traces alone would lose exactly the information needed at the equality step.

Designolle and Farkas \cite{df} give the projective higher-order framework, a spectral definition and constructions. Their Theorem~3 proves several cases of the equivalence between the algebraic and spectral conditions. They also identify a maximal-eigenspace parent and isolate the needed marginal identity in their equation~(17). The all-order argument of the Omega Institute \cite{omega} treats the algebraic--spectral equivalence and the equal-weight parent. We use its idea of deleting letters to obtain resolvent words without repetition. We give the argument in full and specify separately where the bound on a \emph{single} norm enters. This bound supplies scalar compressions at one real parameter, without spectral identities or a rank hypothesis. A triangular inversion then yields the cycles.

In particular, all-order equivalence by itself would not imply \eqref{eq:main}. There could in principle be a tuple with no prescribed spectrum and a smaller maximum. The comparison below excludes this possibility before invoking any word identities.

\subsection{Compatibility and noise}
For background on joint measurements see \cite{hmz,guhne}. Families with different amounts of noise in different settings arise naturally in comparisons of degrees of incompatibility \cite{busch} and in matrix convex approaches \cite{diamond,jewel}. Noise robustness depends on the allowed noise model \cite{hkr,dfk}. Our generalized parameter is the retained fraction of the original measurement. Indeed, when $u_i<1$ the operators
\[
 \frac{M_{ia}-u_iP_{ia}}{1-u_i}
\]
are positive and sum to the identity. At $u_i=1$ summing the positive differences gives zero and forces equality. Uniform white noise prescribes a particular remainder. The distribution proportional to the traces of the effects coincides with uniform noise at equality in our theorem.

The scalar compatibility results for mutually unbiased bases in \cite{dsfb} use spectral upper bounds and joint measurements. For pairs, noisy Fourier conjugates, general incompatibility witnesses and extremality of compatible observables are studied in \cite{chtfour,cht,cct}. These papers distinguish the boundary of a noise region from the finer question of the extremality of a compatible pair in the space of observables. We compute a region, with no uniqueness claim for its parents. Our polynomial construction does not require a group acting transitively on the labels. Compare the symmetry methods of \cite{nguyen} and the adaptive constructions of \cite{adaptive}.

Two operational reasons for keeping the distinction between the noise models are worth recalling. The links with steering in \cite{quintino,uola,ubgp} identify joint measurability as a resource constraint, with quantitative versions in \cite{cs}. In discrimination and related resource theories the dual witness itself matters \cite{cht,ob}. The function $\lambda$ below determines a support value in every nonnegative direction at a rigid tuple. This gives a family of simultaneous witnesses and matching parents for that tuple.

\subsection{What optimization problem is answered?}
For equal weights let $\eta^g$ denote the largest common generalized visibility. Testing any parent against the original projections yields
\[
 \eta^g\le L(\one)/k,\qquad \one=(1,\ldots,1)
\]
where the bold symbol denotes a vector in weight space. We prove that the right side is at least $\lambda(\one)/k$ and characterize its equality cases. We also prove that $\eta^g$ equals this value for each equality case. These two comparisons alone give no lower bound of that size on $\eta^g$ for other tuples.

For universal parent questions see Designolle \cite{sos} and the hierarchy in \cite{df}. The three-setting four-outcome result of Ganz \cite{ganz} concerns a universal bound for that specific pair of parameters. The present proof uses no such universal result. Our construction of approximate parents under a small norm excess has a hypothesis and an error term. Neither can be dropped in an application to global optimization on the basis of the argument here.

\section{The scalar comparison polynomial}\label{sec:roots}
We record the real-variable facts used in the proof and the convexity needed later for the joint region. Write $A-i=A\del\{i\}$, $T+i=T\cup\{i\}$, and $w_B=\prod_{j\in B}w_j$ for a product, with $w_\varnothing=1$. The notation $(m)_b$ denotes a falling factorial, zero when $b>m$ for a nonnegative integer $m$.

\subsection{Adding one setting}
Expansion gives the homogeneous polynomial
\begin{equation}\label{eq:mu}
 \mu_A(t)=\sum_{\substack{B\subseteq A\\|B|\le n}}
  (-1)^{|B|}(n)_{|B|}\,n^{-|B|}w_B t^{n-|B|}.
\end{equation}
It is affine in each weight. Its normalized logarithmic derivative is
\[
 g_A(t)=\frac{\mu_A'(t)}{n\mu_A(t)},\qquad g_\varnothing(t)=1/t.
\]
The elementary deletion and differential identities are
\begin{equation}\label{eq:del}
 \frac{\mu_{T+i}}{\mu_T}=1-w_i g_T,\qquad
 \partial_{w_i}\mu_{T+i}=-\mu'_T/n .
\end{equation}

\begin{lemma}\label{lem:root}
All roots are real for real weights. They are nonnegative for nonnegative weights. Adding a positive weight produces a simple largest root strictly above the former largest root, specified by $w_i g_T(\lambda_{T+i})=1$.
\end{lemma}
\begin{proof}
The empty polynomial has $n$ zero roots. If the preceding roots are real, write them as $x_1,\ldots,x_n$ counting multiplicities. Then
\[
 g_T(t)=\frac1n\sum_j\frac1{t-x_j}.
\]
This function decreases strictly in each complementary interval. On bounded gaps it runs from positive infinity to negative infinity. For $w_i\ne0$ each old root of multiplicity $m$ remains with multiplicity $m-1$, interpreted as absent for $m=1$. The equation $g_T=1/w_i$ gives one new root per bounded gap and a last root on the right for $w_i>0$ or on the left for $w_i<0$. The derivative is strictly negative at the new roots. This accounts for all $n$ roots. Zero weights have no effect.
\end{proof}

For nonnegative weights the sum of the roots is $\sum_{i\in A}w_i$ by \eqref{eq:mu}. For a singleton the top root is its weight. In particular
\begin{equation}\label{eq:rootbounds}
 1/k\le\max_i v_i\le\lambda(v)\le1\qquad(v\in\Delta).
\end{equation}
These bounds will permit a single contour for every target direction.

\begin{lemma}[Scalar recursion]\label{lem:scalar}
Let $f_i(x)=x/(1-w_ix)$. As rational functions,
\begin{equation}\label{eq:scalar}
 t g_A(t)=1+\frac1n\sum_{i\in A}w_i f_i(g_{A-i}(t)).
\end{equation}
\end{lemma}
\begin{proof}
Divide the homogeneity identity $t\mu'_A+\sum_{i\in A}w_i\partial_{w_i}\mu_A=n\mu_A$ by $n\mu_A$ and use \eqref{eq:del}.
\end{proof}

\subsection{The top root as a convex function}
\begin{proposition}\label{prop:grad}
The function $\lambda$ is convex and positively homogeneous on $\R^k$. It is real analytic locally at every point of $\Delta$. At such a point let $\alpha(v)=\nabla\lambda(v)$. With $T=K-i$,
\begin{equation}\label{eq:grad}
 \alpha_i(v)=\frac{(\mu_T^v)'(\lambda(v))}{n(\mu_K^v)'(\lambda(v))},
 \qquad \frac1n\le\alpha_i(v)\le1.
\end{equation}
If $v_i=0$, then $\alpha_i(v)=1/n$.
\end{proposition}
\begin{proof}
Consider the polynomial $p(t,v)=\mu_K^v(t)$. Its value at $e=(1,0)$ is one. Lemma~\ref{lem:root} applied to arbitrary real weights proves hyperbolicity with respect to $e$, since all roots in $x$ of $p((t,v)+xe)$ are real. The closed hyperbolicity cone consists of the points for which all these roots are nonpositive. Here that condition is $t\ge\lambda(v)$. Convexity follows from Gårding's theorem \cite{garding,bgls}. Homogeneity follows by scaling the roots. This argument makes no assumption on the existence of extremizing measurements.

A positive coordinate can be added last at any point of $\Delta$, so the top root is simple. The implicit function theorem and \eqref{eq:del} give the derivative formula. For $v_i=0$ the two polynomials agree. Otherwise $\lambda=\lambda(v)$ lies above every root $x_j$ of $\mu_T^v$. Differentiating $v_i g_T(\lambda)=1$ in $v_i$ gives
\[
 \alpha_i=\frac{(\sum_j y_j)^2}{n\sum_j y_j^2},
 \qquad y_j=(\lambda-x_j)^{-1}>0.
\]
The bounds follow by expanding the square and by Cauchy--Schwarz.
\end{proof}

We will use two consequences repeatedly. Euler's formula gives $v\cdot\alpha(v)=\lambda(v)$. Convexity gives $q\cdot\alpha(v)\le\lambda(q)$ for every $q$. Also, the derivatives $(\mu_K^v)'(\lambda(v))$ have a strictly positive common lower bound on $\Delta$ by continuity and compactness. Lower roots may meet without affecting these conclusions.

\section{Compressed resolvents}\label{sec:jensen}
Fix $w>0$. Independent uniform outcomes will be used throughout. The symbol $\E_T$ averages just the outcomes of $T$. All inequalities in the next two sections concern a real spectral parameter.

\subsection{Why deletion creates a gap}
For $t\ge L(w)$ and $T\subsetneq K$ put
\[
 \delta_T=\frac1n\sum_{j\notin T}w_j .
\]
Holding the outcomes on $T$ fixed and averaging $S_K\le t1$ over the omitted settings gives
\begin{equation}\label{eq:gap}
 t1-S_T\ge\delta_T1 .
\end{equation}
In particular $R_T=(t1-S_T)^{-1}$ exists at the endpoint $t=L(w)$ for every proper set. Denote its mean trace by $r_T=\E_T\tau R_T$.

For $i\notin T$ write $P=P_{ia}$ and $X_{ia,T}=P R_T P$. We use the corner $P\M P$ with unit $P$. In a zero corner every expression supported there is read as zero. The inequality for $A=T+i$ gives
\[
 t1-S_T\ge w_iP+\delta_A1,\qquad
 0\le X_{ia,T}\le (w_i+\delta_A)^{-1}P,
\]
where $\delta_K=0$. Indeed $t1-S_T\ge(w_i+\delta_A)P$. Conjugate by $R_T^{1/2}$ and use $\|Y^*Y\|=\|YY^*\|$ with $Y=PR_T^{1/2}$. The weak bound $w_i X_{ia,T}\le P$ is available even when the full resolvent is singular. Summation over $a$ and traciality yield
\begin{equation}\label{eq:cap}
 w_i r_T\le1 .
\end{equation}

If $A$ is proper, the inverse of $P-w_iX_{ia,T}$ in the corner has norm at most $1+w_i/\delta_A$. In fact the corner argument also works for $A=K$ if $t>L$, using the positive gap $t-L$. For $s_i=a$ the resolvent identity $R_A=R_T+w_iR_TPR_A$ now yields
\begin{equation}\label{eq:corner}
 PR_A=(P-w_i X_{ia,T})^{-1}P R_T,\qquad
 PR_AP=f_i(X_{ia,T}).
\end{equation}

\subsection{A probability measure from all outcomes}
For each $i,T$ consider the probability distribution $\rho_{i,T}$ specified by
\begin{equation}\label{eq:rho}
 \int \phi(x)\dd\rho_{i,T}(x)
 =\E_T\sum_{a=1}^n\tau\big(\phi(X_{ia,T})\big).
\end{equation}
Functional calculus on the right is in each corner, so a constant function of value one contributes $\tau(P_{ia})$. The masses sum to one, and the first moment is $r_T$. In finite dimensions one can literally pool the eigenvalues across outcomes and then average over $T$. A uniform average of the \emph{normalized} corner traces would generally give a different mean.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small]
\draw[ink, thick] (0,0) rectangle (2.7,2.7);
\fill[sea!22] (0,2.7) rectangle (1.35,1.35);
\fill[rust!25] (1.35,1.35) rectangle (2.25,.45);
\fill[ink!30] (2.25,.45) rectangle (2.7,0);
\foreach \x in {1.35,2.25}{
 \draw[ink!50] (\x,0)--(\x,2.7);
 \draw[ink!50] (0,2.7-\x)--(2.7,2.7-\x);}
\node at (.675,2.025) {$X_1$};
\node at (1.8,.9) {$X_2$};
\node[font=\scriptsize] at (2.47,.22) {$X_3$};
\draw[-{Stealth},ink] (3,1.35)--(4.2,1.35);
\draw[ink] (4.55,1.35)--(10,1.35);
\foreach \x in {4.9,6,8.7}{\fill[sea] (\x,1.35) circle (2.7pt);}
\foreach \x in {5.6,8.2}{\fill[rust] (\x,1.35) circle (2.7pt);}
\fill[ink] (9.55,1.35) circle (2.7pt);
\node at (7.25,2.05) {mass $1/6$ per eigenvalue};
\node at (7.25,.6) {mean $\tau(R_T)$};
\node at (1.35,-.45) {ranks $3,2,1$};
\end{tikzpicture}
\caption{One fixed selection on $T$. Off-diagonal blocks of $R_T$ disappear from the trace. Pooling all six eigenvalues preserves its normalized trace without requiring equal ranks.}
\end{figure}

Taking the trace of $tR_A=1+\sum_{i\in A}w_i P_i R_A$ and using \eqref{eq:corner} gives
\begin{equation}\label{eq:trace}
 t r_A=1+\frac1n\sum_{i\in A}w_i\int f_i(x)\dd\rho_{i,A-i}(x).
\end{equation}
The factor $1/n$ averages the label $s_i$ after the corner traces have been summed. All inverses used here exist for proper $A$ at $t\ge L$.

\subsection{Comparison and contradiction}
\begin{lemma}\label{lem:comparison}
For each proper $A$ and $t\ge L$ with $t>\lambda_A$, one has $r_A(t)\ge g_A(t)$.
\end{lemma}
\begin{proof}
Both functions start at $1/t$ for the empty set. In a nonempty proper $A$, every $T=A-i$ has $\lambda_T<\lambda_A$, so induction gives $r_T\ge g_T$. The measure in \eqref{eq:trace} is supported below $1/w_i$, and $f_i$ is increasing and convex there on the nonnegative axis. Jensen's inequality gives $\int f_i\dd\rho_{i,T}\ge f_i(r_T)\ge f_i(g_T)$. Use \eqref{eq:scalar} and $t>0$.
\end{proof}

\begin{proof}[Proof of the inequality in Theorem~\ref{th:rigid}]
If $L<\lambda_K$, choose a real $t$ strictly between $\lambda_K$ and $\max(L,\max_{i\in K}\lambda_{K-i})$, below $\lambda_K$. For $T=K-i$ we would have
\[
 1/w_i\ \ge\ r_T(t)\ \ge\ g_T(t)\ >\ g_T(\lambda_K)=1/w_i,
\]
by \eqref{eq:cap}, Lemma~\ref{lem:comparison} and strict decrease. This contradiction proves the positive-weight case. Continuity of the largest root of a monic real-rooted polynomial and of the finite maximum of norms extends the result to zero weights.
\end{proof}

\section{Stability at a single parameter}\label{sec:down}
Set $t=\lambda(w)+\epsilon$ with $0\le\epsilon\le1$ and $L\le t$. We prove all estimates with this upper bound on the excess. Constants denoted by $C$ may increase from line to line. They are independent of the algebra and of the traces of the outcomes.

\subsection{The initial deficit}
For each proper $T$ and $i\notin T$ put
\[
 D_T=r_T-g_T,\qquad
 V_{i,T}=\E_T\sum_a\|X_{ia,T}-g_TP_{ia}\|_2^2 .
\]
These are nonnegative by comparison and definition. Let $T=K-i$ and $b=1/w_i$. The scalar function $g_T$ is smooth on the compact interval $[\lambda(w),\lambda(w)+1]$, and $g_T(\lambda(w))=b$. Consequently
\begin{equation}\label{eq:start}
 0\le D_T\le b-g_T(t)\le c_i\epsilon,\qquad
 c_i=\frac1n\sum_{\mu_T(x)=0}\frac1{(\lambda(w)-x)^2}.
\end{equation}
The support of $\rho_{i,T}$ lies in $[0,b]$. Using $x^2\le bx$ on that interval gives
\[
 V_{i,T}\le (b-2g_T)r_T+g_T^2\le b(b-g_T).
\]
For the last inequality, the affine expression in $r_T$ takes the values $g_T(b-g_T)$ and $(b-g_T)^2$ at the endpoints $g_T,b$. Thus the top-level variance is $O(\epsilon)$ even though at $t=L$ the inverse at the full set might not exist.

\subsection{Propagation down the subset lattice}
For $0\le x,g<1/w_i$ the exact remainder is
\begin{equation}\label{eq:remainder}
 f_i(x)-f_i(g)-f_i'(g)(x-g)
 =\frac{w_i(x-g)^2}{(1-w_ix)(1-w_ig)^2}.
\end{equation}
It dominates $w_i(x-g)^2$ and $f_i'(g)\ge1$. Subtracting \eqref{eq:scalar} from \eqref{eq:trace} for each nonempty proper $A$ yields
\begin{equation}\label{eq:prop}
 tD_A\ge\frac1n\sum_{i\in A}w_i
       (D_{A-i}+w_i V_{i,A-i}).
\end{equation}
The linear term integrates to $f_i'(g_{A-i})D_{A-i}$, which explains why the derivative can be replaced by one even though an individual compression can be below its target.

\begin{proposition}\label{prop:comp}
Every proper $T$ satisfies $D_T\le C\epsilon$. For every $i\notin T$, $V_{i,T}\le C\epsilon$ and
\begin{equation}\label{eq:comp}
 \|P_iR_TP_i-g_TP_i\|_2\le C\sqrt\epsilon
\end{equation}
for every selection.
\end{proposition}
\begin{proof}
Start with \eqref{eq:start} and its variance estimate. On the step from $A$ to $A-i$ multiply the bound on $D_A$ by at most $n(\lambda(w)+1)/w_i$ for $D_{A-i}$ and $n(\lambda(w)+1)/w_i^2$ for $V_{i,A-i}$. Every pair with $T+i\ne K$ occurs in such a step. A single nonnegative squared norm in $V_{i,T}$ is at most $n^{|T|}V_{i,T}$. Taking square roots proves the assertion.
\end{proof}

At equality we have all scalar compressions \eqref{eq:comp} exactly at the same real parameter. We have learned nothing yet about their values at other parameters. An analytic continuation from one point would be invalid. The next step uses a finite triangular system instead.

\section{Resolvent words and unbiased cycles}\label{sec:words}
For an indeterminate $z$ define
\begin{equation}\label{eq:H}
 H_A(z)=\sum_{B\subseteq A} h_{A,B}(z)W_B,\qquad
 h_{A,B}(z)=\frac{w_B\mu_{A\del B}(z)}
                   {z^{|B|+1}\mu_A(z)} .
\end{equation}
This operator-valued rational function uses each setting at most once in each monomial. It is defined regardless of any identities for the projections. Its advantage is that averaging out a letter replaces a single occurrence of a projection by a scalar.

\subsection{Two identities}
\begin{lemma}\label{lem:H}
The word expression and its scalar mean satisfy
\begin{align}
 zH_A&=1+\sum_{i\in A}w_i\frac{\mu_{A-i}}{\mu_A}P_iH_{A-i},
 \label{eq:Hrec}\\
 \E_A H_A&=\left(\sum_{B\subseteq A}h_{A,B}
               \frac{|B|!}{n^{|B|}}\right)1=g_A1 .
 \label{eq:Hmean}
\end{align}
\end{lemma}
\begin{proof}
The empty word in $zH_A$ has coefficient one. Grouping each nonempty word by its first letter gives \eqref{eq:Hrec}, since the intermediate polynomial $\mu_{A-i}$ cancels. By independence the expected value of $W_B$ is $|B|!n^{-|B|}1$. In the recursion $P_i$ is independent of $H_{A-i}$. Thus induction from $H_\varnothing=1/z$ gives the scalar recurrence \eqref{eq:scalar} because $\mu_{A-i}/\mu_A=(1-w_i g_{A-i})^{-1}$.
\end{proof}

We will also need a mean with one label fixed. It is useful to compute it here, before any positivity arguments.
\begin{lemma}[Conditional mean]\label{lem:conditional}
For $i\in A$, $T=A-i$, let $m_i(z)=\mu'_T(z)/(n\mu_A(z))$. Then
\begin{equation}\label{eq:cond}
 \E_T H_A(z)=m_i(z)P_i+
 \frac{n g_A(z)-m_i(z)}{n-1}(1-P_i).
\end{equation}
\end{lemma}
\begin{proof}
Let $U$ be the sum of $h_{A,B}|B|!n^{-|B|}$ over $B$ containing $i$. Each such term acquires the operator factor $nP_i$ when the label is fixed instead of averaged. Hence the coefficient on $P_i$ is $g_A+(n-1)U$ and the complementary coefficient is $g_A-U$. To evaluate $U$, remove $i$ from each index and obtain
\begin{equation}\label{eq:U}
 U=\frac{w_i}{nz^2\mu_A}
 \sum_{B\subseteq T}(|B|+1)!\frac{w_B}{(nz)^{|B|}}\mu_{T\del B}.
\end{equation}
We claim that the sum equals $z^2\mu_T''/(n(n-1))$. For a squarefree monomial of degree $a$ in the weights of $T$, factor out $z^{n-a}/n^a$. By \eqref{eq:mu} the remaining coefficient is
\[
 \sum_{b=0}^a\binom ab(b+1)!(-1)^{a-b}(n)_{a-b}
 =a![x^a]\frac{(1-x)^n}{(1-x)^2}=(-1)^a(n-2)_a .
\]
Here $[x^a]$ extracts the indicated coefficient and the equality uses the series for $(1-x)^{-2}$. This is precisely the result of differentiating twice with the stated normalization. In particular the apparent negative powers for $a>n$ vanish. Now
\[
 g_A+(n-1)U
 =\frac{\mu_A'+w_i\mu_T''/n}{n\mu_A}
 =\frac{\mu_T'}{n\mu_A}.
\]
The complementary coefficient follows from the unconditional mean.
\end{proof}

\subsection{Comparison with the actual inverse}
Return to the parameter $t$ of Section~\ref{sec:down}. For proper $A$ all coefficients in \eqref{eq:H} remain bounded on the interval in \eqref{eq:start}, since $t$ stays above every root of $\mu_A$. We show
\begin{equation}\label{eq:RH}
 \|R_A(t)-H_A(t)\|_2\le C\sqrt\epsilon\qquad(A\subsetneq K).
\end{equation}
The assertion holds with zero error for the empty set. For $T=A-i$, $P=P_i$, $X=PR_TP$, let $b_i=(1-w_i g_T)^{-1}$. Then
\[
 (P-w_iX)^{-1}-b_iP
 = w_i b_i(P-w_iX)^{-1}(X-g_T P).
\]
The scalar $b_i$ is bounded by compactness and the corner inverse by the gap for $A$. Thus the left side has $2$-norm at most $C\sqrt\epsilon$. Multiplication on either side by a bounded operator changes this estimate by at most the operator norm factor, by traciality. Equation~\eqref{eq:corner} and the bound on $R_T$ give
\[
 \|P_iR_A-b_iP_iR_T\|_2\le C\sqrt\epsilon .
\]
Replace $R_T$ here by $H_T$ using induction. Sum after multiplying by $w_i$, apply \eqref{eq:Hrec} and the resolvent identity for $tR_A$, and divide by $t\ge\lambda(w)>0$. This proves \eqref{eq:RH}.

\subsection{Triangular recovery}
Compress \eqref{eq:H} by $P_i$ for $i\notin A$. After subtracting \eqref{eq:Hmean} compressed by the same projection, we obtain
\[
 \left\|\sum_{B\subseteq A}h_{A,B}(t) E_{i,B}\right\|_2
 \le C\sqrt\epsilon
\]
by \eqref{eq:RH} and \eqref{eq:comp}. The diagonal coefficient
\[
 h_{A,A}(t)=w_A t^{n-|A|-1}/\mu_A(t)
\]
has positive minimum on the compact interval. All other coefficients are bounded. Starting with $E_{i,\varnothing}=0$, subtract the smaller-set terms and divide by the diagonal coefficient at each step. This proves the first bound in \eqref{eq:stab}. By faithfulness it also gives the exact cycle equations at $\epsilon=0$.

Only at this step do we divide by a product of all the weights in a subset. Uniform constants as a tested weight tends to zero should therefore not be inferred. Once the cycles have been extracted, the subsequent change of weights uses no such division.

\section{Traces, ranks and divisibility}\label{sec:rank}
Consider two projections $P,Q$ from different settings. The calculation so far gives
\[
 \|PQP-P/n\|_2,\ \|QPQ-Q/n\|_2\le C\sqrt\epsilon.
\]
A direct trace estimate would give only square-root accuracy. A support projection gives a stronger conclusion.

\begin{lemma}\label{lem:support}
For projections in a finite tracial von Neumann algebra and $\theta>0$,
\[
 (\tau(P)-\tau(Q))_+\le\theta^{-2}\|PQP-\theta P\|_2^2 .
\]
\end{lemma}
\begin{proof}
Let $F$ be the support of $PQP$. The polar decomposition of $QP$ gives a partial isometry with initial projection $F$ and final projection dominated by $Q$. Thus $F\le P$ and $\tau(F)\le\tau(Q)$. Since $PQP$ vanishes on $P-F$, the squared error there is exactly $\theta^2(P-F)$. Taking traces proves the claim.
\end{proof}

Set $\theta=1/n$ and exchange $P$ and $Q$. Their traces differ by at most $C\epsilon$. Fixing $P$ and averaging over a complete second row proves $|\tau(P)-1/n|\le C\epsilon$. In the exact case any two such projections are equivalent by a partial isometry. In matrices all have rank $d/n$.

\begin{corollary}[Rank gap]\label{cor:gap}
For a fixed strictly positive $w$ there is $c>0$, depending only on $n,k,w$, such that in dimension $d$
\begin{equation}\label{eq:rankgap}
 L(w)-\lambda(w)\ge c\max_{i,a}\left|
       \frac{\operatorname{rank}(P_{ia})}{d}-\frac1n\right|.
\end{equation}
In particular the gap is at least $c/(nd)$ if $n$ does not divide $d$. It is at least $c/n$ if some outcome vanishes.
\end{corollary}
\begin{proof}
Take $c$ at most one and at most the reciprocal of the positive constant in the trace estimate. The bound for excess exceeding one is then automatic. If $n\nmid d$, the nonzero integer $n\operatorname{rank}(P_{ia})-d$ has absolute value at least one.
\end{proof}

There is a useful variant for central summands. Given a nonzero central projection $Z$, the projections $ZP_{ia}$ form measurements with unit $Z$. Each selected norm is at most the original norm. Apply the result with trace $\tau(Z\,\cdot\,)/\tau(Z)$. This gives
\begin{equation}\label{eq:central}
 |\tau(ZP_{ia})-\tau(Z)/n|\le C\epsilon\,\tau(Z)
\end{equation}
uniformly over $Z$. Similarly the squared cycle error localized to $Z$ is at most $C\epsilon\tau(Z)$. The estimates therefore cannot be explained by cancellation of trace defects of opposite sign in disjoint central summands.

\section{All weights and individual spectra}\label{sec:circle}
Fix any $v\in\Delta$. In the rest of the proof $S_A,\mu_A,g_A,H_A$ and $f_i$ use $v$ in place of $w$, unless otherwise indicated. We first work on $|z|=3$. All selected sums are positive contractions. Every scalar root belongs to $[0,1]$, so
\[
 \|(z1-S_A)^{-1}\|\le 1/2,\qquad |g_A(z)|\le1/2 .
\]
All word coefficients in \eqref{eq:H} are uniformly bounded by compactness, including when some coordinates vanish. Write $R_A(z)=(z1-S_A)^{-1}$.

\subsection{Reconstructing the resolvent}
For every $i\notin T$, by the cycle bound,
\begin{equation}\label{eq:complexcomp}
 \|P_iH_T(z)P_i-g_T(z)P_i\|_2
 =\left\|\sum_{B\subseteq T}h_{T,B}(z)E_{i,B}\right\|_2
 \le C\sqrt\epsilon .
\end{equation}
We now show
\begin{equation}\label{eq:RHz}
 \|R_A(z)-H_A(z)\|_2\le C\sqrt\epsilon
 \qquad (A\subseteq K)
\end{equation}
on the entire circle. This time we start with \eqref{eq:complexcomp}, and the conclusion includes $A=K$.

Suppose \eqref{eq:RHz} is known for smaller sets and take $T=A-i$. Then $X=P_iR_TP_i$ differs from $g_T P_i$ by at most $C\sqrt\epsilon$ in $2$-norm. The operators here need not be self-adjoint. The bounds $v_i\|X\|,v_i|g_T|\le1/2$ give norm bounds of two for both inverses used in \eqref{eq:corner} and its scalar counterpart. Subtract the inverses, multiply by $P_iR_T$ and use the induction assumption. The result is
\begin{equation}\label{eq:delcomplex}
 \left\|P_iR_A-\frac{\mu_T}{\mu_A}P_iH_T\right\|_2
 \le C\sqrt\epsilon .
\end{equation}
Summing as in \eqref{eq:Hrec} proves \eqref{eq:RHz}. The base case is exact. This argument applies with error zero to any tuple satisfying all the cycle identities, with no initial norm test.

\subsection{Trace comparison for each selection}
\begin{proposition}\label{prop:single}
For every selection and $A$,
\begin{equation}\label{eq:single}
 |\tau R_A(z)-g_A(z)|\le C\sqrt\epsilon\qquad(|z|=3).
\end{equation}
If the cycle equations hold, equality of the two functions is exact.
\end{proposition}
\begin{proof}
In \eqref{eq:delcomplex} take traces. By cyclicity and \eqref{eq:complexcomp}, $\tau(P_iH_T)=g_T\tau(P_i)+O(\sqrt\epsilon)$. The trace estimate of Section~\ref{sec:rank} replaces $\tau(P_i)$ by $1/n$ with error $O(\epsilon)$. We obtain
\[
 \tau(P_iR_A)=\frac1n\frac{g_T}{1-v_i g_T}+O(\sqrt\epsilon).
\]
Now use $zR_A=1+\sum_i v_iP_iR_A$, summing over $A$, and \eqref{eq:scalar}. For the last assertion the exact pair equations already imply the trace identity by Lemma~\ref{lem:support}, and all the other steps are exact.
\end{proof}

\begin{proof}[Completion of Theorems~\ref{th:main} and \ref{th:rigid}]
We have proved the norm inequality and the implication from one equality to the cycles. For exact cycles, integrate the identity of Proposition~\ref{prop:single} against $p(z)\dd z/(2\pi\mathrm i)$ counterclockwise on $|z|=3$ for any polynomial $p$. The left integral is $\tau p(S_A)$ by the spectral theorem. On the right each root contributes $p(x)/n$ per copy. Measures on the compact interval $[0,1]$ are determined by these integrals by uniform polynomial approximation. Thus every selection has precisely the asserted distribution.

Faithfulness identifies the spectrum of a self-adjoint element with the support of its trace distribution. Indeed any open interval meeting the spectrum supports a nonnegative continuous function nonzero on the spectrum, with strictly positive trace after functional calculus. The top root is therefore attained by every selection. Scaling gives all nonnegative weights, including the trivial all-zero case separately. In finite dimensions multiply masses by $d$ to obtain eigenvalue multiplicities and the determinant identity. Finally specialize to unit weights for Theorem~\ref{th:main}.
\end{proof}

\subsection{An extra power after averaging}
The error in \eqref{eq:single} improves after averaging. We give the proof since this improvement controls spectral outliers.

\begin{proposition}\label{prop:average}
Uniformly for $v\in\Delta$, $A\subseteq K$ and $|z|=3$ one has
\[
 |r_A(z)-g_A(z)|\le C\epsilon,\qquad
 r_A(z)=\E_A\tau R_A(z).
\]
\end{proposition}
\begin{proof}
Use the trace formula \eqref{eq:trace} in its algebraic form, replacing the integral by $\E_T\sum_a\tau f_i(X_{ia,T})$. This expression is meaningful for the complex parameter by the corner inverse formula. There is no positive measure assertion for the complex compression. In \eqref{eq:remainder} replace $x$ by $X$ and $g$ by $g_TP$ in the corner. All factors commute there since they are functions of one operator. The remainder has trace bounded in absolute value by
\[
 8v_i\|X-g_TP\|_2^2\le C\epsilon.
\]
Indeed apply tracial Cauchy--Schwarz to the two factors of $X-g_TP$, absorbing the uniformly bounded inverses using $\|AB\|_2\le\|A\|\|B\|_2$. The estimate for $X-g_TP$ follows from \eqref{eq:complexcomp} and \eqref{eq:RHz}.

Summing the constant term over corners gives $f_i(g_T)$. The linear term sums and averages to $f_i'(g_T)(r_T-g_T)$, because $\sum_a\tau(P_{ia}R_TP_{ia})=\tau R_T$. Consequently
\[
 z(r_A-g_A)=\frac1n\sum_{i\in A}v_i f_i'(g_{A-i})
            (r_{A-i}-g_{A-i})+O(\epsilon).
\]
All derivatives on the right have modulus at most four. Induction from the empty set proves the estimate.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{th:stab}]
Contour integration as above gives \eqref{eq:mom}. Take $p=(\mu_A^v)^2$. Its size on the circle is at most $4^{2n}$ and the ideal root average vanishes. Each actual term is $\|\mu_A^v(S_A)\|_2^2\ge0$. Bounding an individual term by $n^{|A|}$ times its average proves \eqref{eq:stab2}. The other assertions were established in Sections~\ref{sec:words} and \ref{sec:rank}.
\end{proof}

\section{Spectral transport and tails}\label{sec:tail}
Two consequences of the moment estimates will be helpful. The first tracks all the atoms at a fixed target direction. The second controls the upper tail uniformly even as lower atoms collide.

\subsection{Transport to a finite law}
Write $\nu_A$ for the mean over selections of the trace distribution of $S_A(v)$, and let $\sigma_A$ put mass $1/n$ at each root with repetitions. For probability measures on $[0,1]$ denote by $W_2^2$ the infimum, over joint distributions with the given marginals, of the expected squared difference of the two coordinates.

\begin{proposition}\label{prop:transport}
For fixed $A,v$ one has $W_2(\nu_A,\sigma_A)\le C_{A,v}\sqrt\epsilon$. For every individual selection, the integral of squared distance to the root set against its trace distribution is at most $C_{A,v}\epsilon$.
\end{proposition}
\begin{proof}
Let $x_1<\cdots<x_m$ be the distinct roots and put $q(t)=\prod_{j=1}^m(t-x_j)$. On $[0,1]$,
\[
 \dist(t,\{x_j\})^2\le C_{A,v}q(t)^2
\]
by simplicity of the factors and compactness away from the zeros. Apply \eqref{eq:mom} to $q^2$ and use positivity to bound individual selections as well. Map each $t$ to a nearest root, breaking ties toward the left. This transports $\nu_A$ to a discrete law $\widetilde\nu$ at squared cost $O_{A,v}(\epsilon)$.

For each $j$ choose a polynomial $p_j$ taking value $\delta_{ij}$ at $x_i$ and with derivative zero at every $x_i$. Explicitly, if $\ell_j$ is the Lagrange cardinal polynomial, use
\[
 p_j(t)=(1-2\ell_j'(x_j)(t-x_j))\ell_j(t)^2 .
\]
Taylor's inequality on the interval joining a point to its nearest root shows that the difference between $p_j$ there and its value at the chosen root is bounded by a constant times the squared displacement. Thus
\[
 |\widetilde\nu(\{x_j\})-\sigma_A(\{x_j\})|
 \le O_{A,v}(\epsilon)+\left|\int p_j\dd(\nu_A-\sigma_A)\right|
 =O_{A,v}(\epsilon).
\]
Leave common masses fixed and send the excess masses to the deficits, at additional squared cost at most their total mass. Composing the two transports increases the sum of the costs by a factor of at most two, by $(a+b)^2\le2a^2+2b^2$.
\end{proof}

\subsection{A uniform upper tail}
For the full set, abbreviate $\lambda=\lambda(v)$ and $\mu=\mu_K^v$. Since $\lambda$ is simple, for $x\ge\lambda$ one has
\[
 \mu(x)=(x-\lambda)\prod_{j=1}^{n-1}(x-x_j)
 \ \ge\ (x-\lambda)\mu'(\lambda)
\]
where now $x_j$ list the other roots with multiplicity. The positive minimum of $\mu'(\lambda)$ on $\Delta$ and \eqref{eq:stab2} imply
\begin{equation}\label{eq:tail}
 \|(S_s(v)-\lambda(v)1)_+\|_2\le C\sqrt\epsilon
 \quad\text{for all }s,\ v\in\Delta .
\end{equation}
Here $X_+$ denotes the positive part of a self-adjoint element. In particular, the spectral projection above $\lambda(v)+h$ has trace at most $C\epsilon/h^2$ for every $h>0$. The proof uses separation only of the top root. It remains valid when a target direction is supported on a singleton.

\section{A simultaneous marginal formula}\label{sec:res}
Fix $v\in\Delta$. We first construct a family of self-adjoint operators whose total and marginals have prescribed values for \emph{every} tuple. This avoids having to posit an unbiased tuple to determine the coefficients.

\subsection{The residue at the top root}
Define
\[
 J_s(v)=\res_{z=\lambda} H_K(z)
 =\sum_{B\subseteq K}
 \frac{v_B\mu_{K\del B}(\lambda)}
      {\lambda^{|B|+1}\mu'(\lambda)}W_B .
\]
All coefficients are real, and $\|W_B\|\le |B|!$. The bounds \eqref{eq:rootbounds} and the minimum derivative bound show that $\|J_s(v)\|\le C_{k,n}$ on the whole simplex. The definition uses no inequality for $S_s$.

\begin{proposition}\label{prop:res}
Let $\alpha_i=\partial_{v_i}\lambda(v)$ and $\beta_i=(1-\alpha_i)/(n-1)$. Then
\begin{align}
 n^{1-k}\sum_s J_s(v)&=1,\label{eq:resone}\\
 n^{1-k}\sum_{s:s_i=a}J_s(v)
 &=\alpha_iP_{ia}+\beta_i(1-P_{ia}).\label{eq:resmarg}
\end{align}
The right side of \eqref{eq:resmarg} is $B_{ia}(d)$ with $d_i=(n\alpha_i-1)/(n-1)\in[0,1]$.
\end{proposition}
\begin{proof}
The residue of $g_K$ is $1/n$. Average using \eqref{eq:Hmean} and multiply by $n$ to obtain \eqref{eq:resone}. The conditional mean over the $n^{k-1}$ labels with $s_i=a$ is given by \eqref{eq:cond}. The residue of $m_i$ there is precisely \eqref{eq:grad}. Taking the other residue gives $\beta_i$. The claimed interval follows from Proposition~\ref{prop:grad}.
\end{proof}

\subsection{A positive polynomial substitute}
There is no a priori positivity assertion for $J_s(v)$. To compare it to a positive operator, define
\begin{equation}\label{eq:F}
 D(z)=z^{k+1}\mu(z),\qquad
 F(z)=\frac{D(z)}{(z-\lambda)D'(\lambda)}.
\end{equation}
The quotient is a real polynomial with $F(\lambda)=1$. Its coefficients are uniformly bounded on $\Delta$ since $D'(\lambda)=\lambda^{k+1}\mu'(\lambda)$ is bounded away from zero. Multiplication by $D$ clears all denominators of $H_K$, including its apparent pole at zero. In particular $F^2 H_K$ has no pole except possibly a simple pole at $\lambda$, with residue $J_s(v)$.

\begin{lemma}\label{lem:positive}
For $Q_s=F(S_s(v))^2$ one has $Q_s\ge0$ and
\[
 \|Q_s-J_s(v)\|_2\le C\sqrt\epsilon
\]
uniformly in $s,v$. At exact equality $J_s(v)$ is the spectral projection of $S_s(v)$ at $\lambda(v)$.
\end{lemma}
\begin{proof}
Integrate $F(z)^2(R_K(z)-H_K(z))$ around $|z|=3$ with factor $1/(2\pi\mathrm i)$. The resolvent integral is $Q_s$ by polynomial functional calculus. The second integral is $J_s(v)$ by the pole calculation. Now use \eqref{eq:RHz} and the uniform bound on $F$. The square is positive by self-adjointness. In the exact case the spectrum lies in the roots by Theorem~\ref{th:rigid}, and $F$ vanishes at every other root.
\end{proof}

\subsection{Restoring positivity and normalization}
Set $c_0=n^{1-k}$ and write $J_s=J_s^+-J_s^-$ for its positive and negative parts. By positivity of $Q_s$,
\[
 \|J_s^-\|_2^2\le\tau(J_s^-(Q_s-J_s))
 \le\|J_s^-\|_2\|Q_s-J_s\|_2 .
\]
Consequently $B_s=c_0J_s^+$ satisfies
\[
 T=\sum_s B_s=1+c_0\sum_s J_s^-\ge1,\qquad
 \|T-1\|_2\le C\sqrt\epsilon.
\]
Use a single congruence on all outcomes to form
\begin{equation}\label{eq:repair}
 G_s=T^{-1/2}B_s T^{-1/2}.
\end{equation}
This is a parent. For $x\ge1$, $0\le1-x^{-1/2}\le (x-1)/2$. Spectral calculus gives $\|T^{-1/2}-1\|_2\le C\sqrt\epsilon$ and $\|T^{-1/2}\|\le1$. Expanding the difference on the left and right of $B_s$, whose operator norm is uniformly bounded, gives
\[
 \|G_s-c_0J_s\|_2\le C\sqrt\epsilon .
\]
By summation and \eqref{eq:resmarg}, this proves \eqref{eq:approx} at every $d$ corresponding to a gradient.

There is also a construction starting directly from the squares $c_0Q_s$. Put $U=\sum_s c_0Q_s$. Then $\|U-1\|_2\le C\sqrt\epsilon$, although $U$ might be singular. Add $(1-U)_+/n^k$ to each positive summand. The new sum is $1+(U-1)_+$, at least one, and each change costs $O(\sqrt\epsilon)$ in $2$-norm. The same congruence proves the estimate for this version. Both procedures work in the algebra generated by the original projections with continuous functional calculus.

\section{The compatibility regions}\label{sec:region}
We complete the proof of Theorem~\ref{th:parent}. The argument separates into a witness inequality, a convex description independent of the underlying algebra and an implementation by classical processing of labels.

\subsection{A weighted witness}
Take a parent with marginals $M_{ia}\ge u_iP_{ia}$. Traciality implies $\tau(P_{ia}M_{ia})\ge u_i\tau(P_{ia})$. Thus for every $v\in\Delta$,
\begin{align}
 v\cdot u
 &\le\sum_{i,a}v_i\tau(P_{ia}M_{ia})
   =\sum_s\tau(S_s(v)G_s)\label{eq:witness}\\
 &\le\lambda(v)+\sum_s\tau((S_s(v)-\lambda(v)1)_+G_s)
 \le\lambda(v)+C\sqrt\epsilon.\nonumber
\end{align}
We used $\sum_sG_s=1$, $0\le G_s\le1$ and \eqref{eq:tail}. For white-noise marginals the first inequality is equality at $u=a(d)$. More generally, if $\max_{i,a}\|M_{ia}-B_{ia}(d)\|_2\le\eta$, tracial Cauchy--Schwarz gives
\begin{equation}\label{eq:relaxed}
 v\cdot a(d)\le\lambda(v)+C\sqrt\epsilon+\sqrt n\,\eta ,
\end{equation}
since $\sum_a\|P_{ia}\|_2\le\sqrt n$ in each setting.

\subsection{Downward hulls}
Let $\mathcal A=\{\alpha(v):v\in\Delta\}$. It is compact and contained in $[1/n,1]^k$ by Proposition~\ref{prop:grad}. Its convex hull is compact by finite-dimensional Carathéodory. We have
\begin{equation}\label{eq:hull}
 V_*=\{u\in[0,1]^k:\ u\le y\text{ coordinatewise for some }
                       y\in\operatorname{conv}\mathcal A\}.
\end{equation}
Indeed, every gradient lies in $V_*$ and realizes the corresponding support value, by convexity and homogeneity. The set on the right is compact, convex and closed under decreasing nonnegative coordinates. For a normal $q\in\R^k$, replacing negative coordinates by zero preserves the support value of any such downward set, because a maximizing point can be set to zero in those coordinates. The replacement cannot decrease the pairing with a nonnegative point. Thus any strict separator of a point of $V_*$ from the right side could be taken nonnegative and normalized into $\Delta$. The support values there are $\lambda$, a contradiction.

The same observation gives a distance estimate. If $u\in[0,1]^k$ satisfies $v\cdot u\le\lambda(v)+b$ for every $v\in\Delta$, with $b\ge0$, then
\begin{equation}\label{eq:distance}
 \dist(u,V_*)\le\sqrt{k}\,b .
\end{equation}
For a point outside, take the unit vector from its Euclidean nearest point in $V_*$ toward $u$. Its separating gap equals the distance, by the nearest-point variational inequality. Replacing the negative coordinates by zero and using the sum of the remaining coordinates, at most $\sqrt{k}$, proves \eqref{eq:distance}. Apply this to \eqref{eq:witness} for the desired outer estimate.

\subsection{Mixing parents and erasing labels}
Given $d\in D_*$, \eqref{eq:hull} supplies $y\ge a(d)$ which is a convex combination of at most $k+1$ gradients. Form the same convex combination of the corresponding parents constructed in Section~\ref{sec:res}. By linearity its marginals differ by at most $C\sqrt\epsilon$ in $2$-norm from the white-noise marginals with parameters
\[
 d_i'=(ny_i-1)/(n-1)\ge d_i.
\]
If $d_i'>0$, retain label $i$ with probability $p_i=d_i/d_i'$ and otherwise output an independent uniform label. When $d_i'=0$, take $p_i=0$. This classical operation is realized by the parent
\[
 \widehat G_t=\sum_{s\in[n]^K}G_s
          \prod_{i\in K}\big(p_i\one_{\{s_i=t_i\}}+(1-p_i)/n\big).
\]
Its $i$th marginal is $p_iM_{ia}+(1-p_i)1/n$. The intended white-noise fraction is therefore obtained with the same or smaller error. This proves the full inner approximation \eqref{eq:approx}.

At zero error we have obtained every $d\in D_*$ exactly, and \eqref{eq:witness} gives the reverse inclusion. Every $u\in V_*$ is dominated by a convex combination $y$ of gradients. The exact parent for $a^{-1}(y)$ dominates $y_iP_{ia}$ in each marginal, hence implements $u$. This gives $\V=V_*$. Lemma~\ref{lem:positive} and \eqref{eq:resmarg} give \eqref{eq:top}. Finally, if $v>0$ and $v\cdot u=\lambda(v)$, perturb $v$ by $\pm h e_i$ for small $h>0$ in the homogeneous support inequality. Differentiation gives $u_i=\partial_{v_i}\lambda(v)$ for each $i$. This finishes Theorem~\ref{th:parent}.

\subsection{A symmetric error statement for white noise}
For completeness, let $\D_\eta$ be the set of $d\in[0,1]^k$ for which some parent has the marginal error in \eqref{eq:relaxed} at most $\eta$. Define
\[
 \rho(v)=\frac{n\lambda(v)-1}{n-1}\quad(v\in\Delta).
\]
Then $D_*=\{d\in[0,1]^k:v\cdot d\le\rho(v)\ \forall v\in\Delta\}$. The function $\rho$ really is the support function on $\Delta$, since $a^{-1}(\alpha(v))$ attains it. Applying the distance argument directly in these coordinates gives
\[
 \sup_{d\in\D_\eta}\dist(d,D_*)\le
 \sqrt k\,\frac{n}{n-1}\big(C\sqrt\epsilon+\sqrt n\,\eta\big).
\]
Together with $D_*\subseteq\D_{C'\sqrt\epsilon}$ this gives Hausdorff distance $O(\sqrt\epsilon)$ for the relaxed region at that tolerance. It would be incorrect to put $\eta=0$ in the inner inclusion when $\epsilon>0$. The metric here uses the given trace. Other criteria for approximate joint measurement, for instance those in \cite{bh}, can penalize errors on rare subspaces differently.

\section{Optimal parents and their supports}\label{sec:optimal}
The preceding construction produces one optimal parent in each direction. We next describe restrictions on \emph{all} optimal parents. The distinction matters even for three qubit measurements.

\subsection{An exact slack identity}
Assume the cycle equations hold. Fix $v\in\Delta$ and write $\Pi_s=\one_{\{\lambda\}}(S_s(v))$. For a parent at $u\in\V$, write $A_{ia}=M_{ia}-u_iP_{ia}\ge0$. Subtract both stages of \eqref{eq:witness} to obtain
\begin{align}
 \lambda-v\cdot u
 &=\sum_{i,a}v_i\|A_{ia}^{1/2}P_{ia}\|_2^2
   +\sum_s\|(\lambda1-S_s)^{1/2}G_s^{1/2}\|_2^2 .
 \label{eq:slack}
\end{align}
All summands are nonnegative. In particular, optimality in direction $v$ is equivalent, for a feasible parent, to the conditions
\begin{equation}\label{eq:face}
 M_{ia}P_{ia}=u_iP_{ia}\ \ (v_i>0),\qquad
 G_s=\Pi_sG_s\Pi_s\ \ (\text{all }s).
\end{equation}
Indeed zero $2$-norm implies vanishing by faithfulness. For the second condition the kernel projection of $\lambda1-S_s$ is $\Pi_s$. Conversely \eqref{eq:face} kills both terms in \eqref{eq:slack}.

There is a common positive number $\gamma$ such that $\lambda(v)$ exceeds the second largest root of $\mu_K^v$ by at least $\gamma$ throughout $\Delta$. This follows by continuity of the ordered roots, compactness, $n\ge2$ and simplicity at the top. Since the spectrum is exactly the root set, \eqref{eq:slack} implies
\[
 \sum_s\tau((1-\Pi_s)G_s)\le(\lambda-v\cdot u)/\gamma.
\]
With $0\le G_s\le1$ this gives
\begin{equation}\label{eq:leak}
 \sum_s\|G_s-\Pi_sG_s\Pi_s\|_2^2
 \le 4(\lambda-v\cdot u)/\gamma .
\end{equation}
To see this, split $G-\Pi G\Pi=(1-\Pi)G+\Pi G(1-\Pi)$. Each term has squared $2$-norm at most $\tau((1-\Pi)G)$ by $G^2\le G$. Thus near-optimal parents concentrate on the selected top spaces even when these spaces have large rank.

\subsection{Near exposure of the visibility vector}
For a positive $v$ the same slack controls displacement in visibility space. In fact there is a version that allows a tuple with small positive excess.

\begin{proposition}\label{prop:expose}
Fix a strictly positive $v\in\Delta$. Under Theorem~\ref{th:stab}, if $u\in\V$ and $v\cdot u\ge\lambda(v)-b$ with $b\ge0$, then
\[
 \|u-\alpha(v)\|_{\R^k}\le C_v\sqrt{b+\sqrt\epsilon}.
\]
\end{proposition}
\begin{proof}
Take $h_0>0$ small enough that the coordinate segments $v+t e_i$, $|t|\le h_0$, stay positive and the second derivatives of $\lambda$ on them are bounded by some $M$. Homogeneity extends the outer bound of \eqref{eq:witness} to these segments with error at most $(1+h_0)C\sqrt\epsilon$. Taylor's inequality in the two directions gives
\[
 h|u_i-\alpha_i(v)|\le b+(1+h_0)C\sqrt\epsilon+Mh^2/2
 \quad (0<h\le h_0).
\]
Use $h=\sqrt{b+\sqrt\epsilon}$ when it is positive and small enough, and take a limit when it vanishes. In the remaining case use the diameter of the cube.
\end{proof}

\subsection{A spectral window without exact cycles}
The preceding leakage estimate also has a version requiring no spectral gap in the actual operators. For $h>0$ let $Q_{s,h}$ be the projection of $S_s(v)$ on $[\lambda(v)-h,\infty)$. The order inequality
\[
 \lambda1-S_s\ge h(1-Q_{s,h})-(S_s-\lambda1)_+
\]
and the first stage of \eqref{eq:witness} imply
\[
 h\sum_s\tau((1-Q_{s,h})G_s)
 \le\lambda-v\cdot u+C\sqrt\epsilon .
\]
Thus any feasible parent with objective at least $\lambda-b$ has total trace outside the windows at most $(b+C\sqrt\epsilon)/h$. In contrast to \eqref{eq:leak}, here one must specify a window. Moving one eigenvalue slightly off the ideal top root can change its exact spectral projection discontinuously.

\section{Two measurements in any rank}\label{sec:pairs}
For two settings write $x,y$ for the weights. The nontrivial factor of $\mu$ is
\[
 t^2-(x+y)t+(1-1/n)xy .
\]
Its top root is
\begin{equation}\label{eq:pair}
 \lambda(x,y)=\tfrac12\big(x+y+\sqrt{(x-y)^2+4xy/n}\big).
\end{equation}
The pair equations are precisely $PQP=P/n$ and $QPQ=Q/n$ for every selection. An example in rank one consists of the coordinate basis and the Fourier basis on $\C^n$. Tensoring all projections with an identity gives every common rank. The proof of the region did not use a decomposition into such examples.

\subsection{An elementary check of the weighted minimum}
If $P,Q$ are nonzero projections on a finite-dimensional space, let $c=\|PQ\|$. The column operator $B$ from $\operatorname{ran}P\oplus\operatorname{ran}Q$ sending $(u,v)$ to $\sqrt x\,u+\sqrt y\,v$ satisfies $BB^*=xP+yQ$. On its domain $B^*B$ has diagonal blocks $xI,yI$ and off-diagonal map $\sqrt{xy}\,P|_{\operatorname{ran}Q}$ and its adjoint. Bounding its Rayleigh quotient by the scalar two-by-two matrix and then taking a maximizing singular vector pair gives
\[
 \|xP+yQ\|=\tfrac12(x+y+\sqrt{(x-y)^2+4xy c^2}).
\]
If $c=0$, this follows directly by orthogonality. Choose any nonzero $P$ in the first row. Because $\sum_a P Q_a P=P$, some $Q_a$ has $\|P Q_a P\|\ge1/n$. This proves the lower bound \eqref{eq:pair}.

For positive $x,y$, equality of the maximum forces $P Q_a P\le P/n$ for every choice, including the trivial zero corners. The sum identity forces equality in all these inequalities. Exchange the settings to finish. This argument checks both the normalization and the necessity direction of the general theorem at the first nontrivial level.

\subsection{The boundary in visibility coordinates}
For an unbiased pair put $c=1/\sqrt n$. When $x,y>0$ the two gradient coordinates of \eqref{eq:pair} can be parametrized as
\[
 u_1=\cos^2\theta,\qquad u_2=\cos^2(\phi-\theta),
 \qquad 0\le\theta\le\phi=\arccos c.
\]
Indeed \eqref{eq:pair} is the largest eigenvalue of $x aa^*+y bb^*$ for real unit vectors $a=(1,0)$ and $b=(c,\sqrt{1-c^2})$. Maximizing its Rayleigh quotient gives a maximizing vector in the positive cone spanned by $a,b$. This follows also by taking a nonnegative eigenvector, which is a positive linear combination of $a,b$ by the eigenvalue equation. Conversely for an interior angle choose $x,y>0$ with
\[
 x\sin(2\theta)=y\sin(2(\phi-\theta)).
\]
The corresponding unit vector is stationary, hence an eigenvector, and it has positive coordinates. The other eigenvector has opposite signs in its two coordinates, so the positive one gives the largest eigenvalue since the off-diagonal entry is strictly positive. Endpoints follow by continuity.

For $1/n\le u_1\le1$ the largest feasible second coordinate is therefore
\begin{equation}\label{eq:pairboundary}
 u_2=\left(\sqrt{u_1/n}+\sqrt{(1-1/n)(1-u_1)}\right)^2 .
\end{equation}
For $u_1\le1/n$ it is one. This recovers the familiar tradeoff for noisy conjugate bases after the affine change of variables, as in \cite{chtfour,cct}. Here it applies to every pair satisfying the operator relations.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=5.2,font=\small]
 \fill[sea!9] (0,0)--(0,1)--(.25,1)
 -- plot[domain=0:60,samples=61] ({cos(60-\x)^2},{cos(\x)^2})
 --(1,0)--cycle;
 \draw[ink!50,dashed] (.25,0)--(.25,1)--(1,1)--(1,.25)--(0,.25);
 \draw[ink,-{Stealth}] (0,0)--(1.12,0) node[right] {$u_1$};
 \draw[ink,-{Stealth}] (0,0)--(0,1.12) node[above] {$u_2$};
 \draw[sea,very thick] (0,1)--(.25,1)
 -- plot[domain=0:60,samples=61] ({cos(60-\x)^2},{cos(\x)^2})--(1,0);
 \draw[rust,thick] (.46,1.04)--(1.04,.46);
 \fill[rust] (.75,.75) circle (.012);
 \node[anchor=north east,rust] at (.74,.74) {$(3/4,3/4)$};
 \foreach \x/\lab in {.25/{1/4},1/1}{
   \node[below] at (\x,0) {$\lab$};
   \node[left] at (0,\x) {$\lab$};}
 \node[ink] at (.35,.41) {$V_*$};
\end{tikzpicture}
\caption{Generalized visibilities for an unbiased pair with four outcomes. The equal-weight witness is tangent at the symmetric point. The part above both floors $1/4$ corresponds to white noise.}
\end{figure}

\section{Binary measurements and nonuniqueness}\label{sec:binary}
For $n=2$ write $P_{i,\pm}=(1\pm A_i)/2$, with $A_i$ a self-adjoint unitary. The compression conditions for a pair are equivalent to $A_iA_j=-A_jA_i$. Indeed, the diagonal blocks of $A_j$ in the two eigenspaces of $A_i$ vanish exactly under those conditions. The off-diagonal blocks interchange the eigenspaces, which is equivalent to anticommutation.

Conversely suppose all pairs anticommute. For $s_i=\pm1$ one has
\[
 S_s(v)=\frac{\sum_i v_i}{2}1+\frac12\sum_i s_i v_i A_i,
 \qquad \left(\sum_i s_i v_iA_i\right)^2=\|v\|_{\R^k}^2\,1 .
\]
Each $A_i$ has trace zero by conjugation by another generator. Thus the two signs have equal spectral mass for nonzero $v$. The scalar polynomial is quadratic and gives exactly
\[
 \lambda(v)=\frac{\sum_i v_i+\|v\|_{\R^k}}2 .
\]
This checks the higher-order condition using only pairs, in agreement with \cite{df}. For concrete examples let $X,Z$ be the two-by-two matrices interchanging the basis vectors and multiplying the second by $-1$, respectively. Use
\[
 A_i=Z^{\otimes(i-1)}\otimes X\otimes I^{\otimes(k-i)}
 \quad\text{on }(\C^2)^{\otimes k}.
\]
There is one anticommuting factor for each distinct pair of generators.

\subsection{The two regions}
By Euclidean duality the support inequalities reduce to
\[
 \V=\{u\in[0,1]^k:\|(2u-\one)_+\|_{\R^k}\le1\},\qquad
 \D=\{d\in[0,1]^k:\|d\|_{\R^k}\le1\}.
\]
In the first formula take the coordinatewise positive part, since normals are nonnegative. If it is nonzero, a normal proportional to this vector gives the strongest test. These formulas agree with the role of Clifford systems in the matrix diamond approach \cite{diamond}. At a positive supporting direction let $d=v/\|v\|_{\R^k}$. The canonical parent is
\begin{equation}\label{eq:cliff}
 G_s=2^{-k}\left(1+\sum_i s_i d_i A_i\right).
\end{equation}
Here we can see how the top projections and the normalization enter separately. The expression in parentheses is twice a projection and its mean is the identity.

\subsection{Other parents at the same boundary point}
A probability law $p$ on $\{-1,1\}^k$ is unbiased and pairwise independent when
\begin{equation}\label{eq:sign}
 \sum_s p_s s_i=0,\qquad \sum_s p_s s_i s_j=0\quad(i\ne j).
\end{equation}
These moment conditions are equivalent to uniform one- and two-coordinate marginals by expanding the products of the two indicator functions.

\begin{proposition}\label{prop:family}
Let $v>0$ and let $d$ be as in \eqref{eq:cliff}. All laws satisfying \eqref{eq:sign} give optimal parents by
\begin{equation}\label{eq:law}
 G_s=p_s\left(1+\sum_i s_i d_i A_i\right).
\end{equation}
Conversely, among parents that are scalar multiples of the indicated projections outcome by outcome, every optimal parent has this form with \eqref{eq:sign}. If the top projections have rank one in a matrix algebra, this describes all optimal parents.
\end{proposition}
\begin{proof}
For the forward implication, positivity follows from the square identity. The first moments normalize the sum and the second moments give $\sum_s s_i G_s=d_i A_i$. These are the required binary marginals.

Conversely \eqref{eq:face} at positive $v$ prescribes the action of each marginal on its corresponding projection. The two marginals sum to the identity, so the action on the complementary projection is also fixed. Hence their difference is $d_iA_i$. If every $G_s$ is a scalar multiple of the top projection, write it as in \eqref{eq:law} with $p_s\ge0$. Taking traces shows $\sum p_s=1$. The operators $1,A_1,\ldots,A_k$ are orthonormal in tracial $L^2$, since anticommutation and cyclicity give $\tau(A_iA_j)=0$ for $i\ne j$. Comparing coefficients in the sum and the marginal differences now gives \eqref{eq:sign} as $d_j>0$. At rank one \eqref{eq:face} forces the scalar form.
\end{proof}

For three Pauli observables take $A_1=X$, $A_2=Z$, $A_3=\mathrm i XZ$. The top projections have rank one. Expanding the sign law in the eight orthogonal functions $\prod_{i\in B}s_i$ shows that every optimal parent is given by
\[
 p_s=\tfrac18(1+t s_1s_2s_3),\qquad -1\le t\le1.
\]
Indeed all nonconstant coefficients of degree at most two vanish, and positivity gives precisely the interval shown. At either endpoint just four outcomes remain. The visibility exposed by $v$ is unique throughout this family.

\subsection{The number of nonzero effects}
The description by signs gives a sharp counting criterion within the class of parents in \eqref{eq:law}. There is a parent in this class with exactly $k+1$ nonzero effects if and only if a real Hadamard matrix of order $k+1$ exists. None in this class has fewer.

Indeed form the matrix whose rows, indexed by signs of positive probability, are
\[
 \sqrt{p_s}\,(1,s_1,\ldots,s_k).
\]
The columns are orthonormal by \eqref{eq:sign}, so at least $k+1$ rows are required. In the square case the rows also have norm one, forcing $(k+1)p_s=1$ on the support. Clearing this common normalization gives the Hadamard matrix. Conversely, change signs of rows of a Hadamard matrix to make the first column positive. Removing this column leaves $k+1$ distinct sign strings whose uniform law satisfies \eqref{eq:sign}. The effects at these strings are nonzero since their traces are $1/(k+1)$.

For the Pauli example the rank-one assertion of Proposition~\ref{prop:family} makes this lower bound valid for every optimal parent. In larger rank the argument counts only parents which use a scalar times the whole selected top projection at each label. A positive operator supported on a proper subspace of a top space need not have that form.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \shift/\sign/\lab in {0/1/{t=1},6/-1/{t=-1}}{
\begin{scope}[xshift=\shift cm]
\foreach \a in {0,1}{\foreach \b in {0,1}{\foreach \c in {0,1}{
 \coordinate (p\a\b\c) at (2.7*\a+.95*\c,2.7*\b+.76*\c);
}}}
\foreach \a in {0,1}{\foreach \b in {0,1}{
\draw[ink!55] (p\a\b0)--(p\a\b1) (p\a0\b)--(p\a1\b) (p0\a\b)--(p1\a\b);}}
\foreach \a in {0,1}{\foreach \b in {0,1}{\foreach \c in {0,1}{
 \pgfmathtruncatemacro{\val}{(2*\a-1)*(2*\b-1)*(2*\c-1)*\sign}
 \ifnum\val=1 \fill[sea] (p\a\b\c) circle (3.6pt);
 \else \draw[ink,fill=white] (p\a\b\c) circle (2.3pt);\fi
}}}
\node[ink] at (1.83,-.55) {$\lab$};
\end{scope}}
\end{tikzpicture}
\caption{The two four-effect optimal Pauli parents. Filled vertices have mass $1/4$. Projecting either support onto any pair of axes gives each pair of signs exactly once.}
\end{figure}

\section{Stronger stability for binary outcomes}\label{sec:op}
With two outcomes, changing every selected sign gives the complementary sum. This extra symmetry converts one bound on the top eigenvalue into operator-norm estimates for the anticommutators. It also gives two-sided bounds for the exact compatibility regions, with no tolerance in the marginals.

State-dependent anticommutators appear in uncertainty estimates \cite{ktw}. Approximate Clifford representations also arise in dimension bounds for the nuclear norm \cite{rv}. Here the input is a maximum of weighted sums of projections. We give the estimates from this input directly, including a rounding argument within the given algebra.

For a strictly positive test $w$ put
\[
 r=\|w\|_{\R^k},\qquad m=\min_i w_i,\qquad
 \eta=\frac{4\epsilon(r+\epsilon)}{m^2},\qquad
 R=\sqrt{1+(k-1)\eta/2}.
\]
There is no requirement that $w$ sum to one. Define $\{X,Y\}=XY+YX$. We keep $P_{i,\pm}=(1\pm A_i)/2$.

\begin{theorem}\label{th:binary}
If $L(w)\le\lambda(w)+\epsilon$ for $\epsilon\ge0$, then
\begin{equation}\label{eq:anti}
 \|\{A_i,A_j\}\|\le \frac{4\epsilon(r+\epsilon)}{w_iw_j}
 \quad(i\ne j).
\end{equation}
If $\eta\le 1/(4k)$ there are pairwise anticommuting self-adjoint unitaries $B_i$ in the same algebra with
\[
 \max_i\|B_i-A_i\|\le 2k\eta.
\]
These conclusions hold in any unital complex $C^*$-algebra. In the tracial setting, for all $\epsilon\ge0$ one also has
\begin{align}
 R^{-1}D_*&\subseteq\D\subseteq R D_* ,\label{eq:binaryD}\\
 V(1/R)
 &\subseteq\V \subseteq V(R).
 \label{eq:binaryV}
\end{align}
Here $V(t)=\{u\in[0,1]^k:\|(2u-\one)_+\|_{\R^k}\le t\}$. Thus at fixed positive weights both exact regions have Hausdorff distance $O_{k,w}(\epsilon)$ from their respective ideal regions as $\epsilon\downarrow0$.
\end{theorem}

\subsection{Recovering anticommutators by sign averaging}
Put $Y_s=\sum_i w_i s_i A_i$. The upper bound on $S_s(w)$ gives $Y_s\le(r+2\epsilon)1$. Since $Y_{-s}=-Y_s$, we have $\|Y_s\|\le r+2\epsilon$. Consequently
\[
 Z_s=(r+2\epsilon)^2 1-Y_s^2\ge0,\qquad
 \E_s Z_s=4\epsilon(r+\epsilon)1 .
\]
For $i\ne j$,
\[
 \E_s s_i s_j Z_s=-w_iw_j\{A_i,A_j\}.
\]
To verify this equality expand the square. A sign monomial has zero mean unless every exponent is even. The order inequalities
\[
 -\E_s Z_s\le \E_s s_i s_j Z_s\le \E_s Z_s
\]
now prove \eqref{eq:anti} with no factor for the number of sign patterns. This is the step where complementing all labels is essential.

\subsection{Rounding one generator at a time}
Here is the perturbation estimate used for the second assertion. Suppose a list of self-adjoint unitaries has pairwise anticommutators of norm at most $\delta\le1$. Fix its first member $B$. For each other member $X$ take its two components under conjugation by $B$,
\[
 C_X=\tfrac12(X+BXB),\qquad D_X=\tfrac12(X-BXB).
\]
They are respectively even and odd under this involution. In particular $\|C_X\|\le\delta/2$, since $X+BXB=B\{B,X\}$. Both components are self-adjoint contractions. The even part of $X^2=1$ gives
\[
 D_X^2=1-C_X^2\ge(1-\delta^2/4)1 .
\]
Set $\widehat X=D_X(D_X^2)^{-1/2}$. This is a self-adjoint unitary anticommuting with $B$, and
\[
 \|\widehat X-D_X\|\le1-\sqrt{1-\delta^2/4}\le\delta^2/4 .
\]
Thus a single change costs at most $\delta/2+\delta^2/4$.

For two remaining members $X,Y$, the even part of $\{X,Y\}$ is $\{C_X,C_Y\}+\{D_X,D_Y\}$. The even-part projection is contractive, so
\[
 \|\{D_X,D_Y\}\|\le\delta+\delta^2/2.
\]
Replacing both odd parts by their normalized versions increases the right side by at most $\delta^2$, by the preceding bound and contractivity of all four factors. The new error is at most $\delta+3\delta^2/2$. The quadratic increase matters here. Bounding the two corrections to $X,Y$ just by their total norms would give an exponential loss under iteration.

If a previously fixed unitary anticommutes with both $B$ and $X$, it anticommutes with $BXB$, hence with $D_X$. It commutes with $D_X^2$ and therefore anticommutes with $\widehat X$. We may repeat on the remaining members, leaving each chosen generator fixed thereafter.

Starting from $\delta_0=\eta>0$, put $\delta_{j+1}=\delta_j+3\delta_j^2/2$. The inequality $1/\delta_{j+1}\ge1/\delta_j-3/2$ gives
\[
 \delta_j\le\frac{\eta}{1-3j\eta/2}\le 2\eta\qquad (0\le j\le k)
\]
when $\eta\le1/(4k)$. This ensures every step is admissible. Adding the changes proves the stated $2k\eta$ bound. If $\eta=0$ the original generators already satisfy the relations.

\subsection{An exact dimension obstruction}
\begin{corollary}\label{cor:div}
In matrix dimension $d$ with $2^{\lfloor k/2\rfloor}\nmid d$, every binary tuple satisfies
\[
 L(w)-\lambda(w)>
 \frac{\sqrt{r^2+m^2/(4k)}-r}{2}.
\]
\end{corollary}
\begin{proof}
An exact anticommuting family of size $k$ forces the indicated divisibility. To see this, diagonalize its first generator. The second interchanges the two eigenspaces unitarily. Identifying them by that unitary, the first two take the form $Z\otimes I$ and $X\otimes I$. Any remaining generator then has form
\[
 \begin{pmatrix}0&C\\-C&0\end{pmatrix},
 \qquad C^*=-C,\quad C^2=-I .
\]
The resulting self-adjoint unitaries $\mathrm i C$ on the half-dimensional space anticommute pairwise by block multiplication. Induction on $k$ proves divisibility, starting with zero or one generator. If the displayed strict inequality failed then $4\epsilon(r+\epsilon)/m^2\le1/(4k)$ at the actual excess, and rounding would contradict divisibility.
\end{proof}

\subsection{Exact marginal inclusions}
For real coefficients $z_i$ expand the square and use \eqref{eq:anti}. By Cauchy--Schwarz,
\begin{align}
 \left\|\sum_i z_i A_i\right\|^2
 &\le \sum_i z_i^2+\eta\sum_{i<j}|z_i z_j|
 \le R^2\sum_i z_i^2 .\label{eq:signbound}
\end{align}
If $d\ge0$ has Euclidean norm at most $1/R$, the effects
\[
 2^{-k}\left(1+\sum_i s_i d_i A_i\right)
\]
are positive by \eqref{eq:signbound} and have exactly the required white-noise marginals by sign averaging. This proves the inner part of \eqref{eq:binaryD}. For any $u$ in the inner set of \eqref{eq:binaryV}, take $d=(2u-\one)_+$. The resulting white-noise marginals dominate the required multiples of the original projections.

For the outer inclusions, in every direction $v\ge0$ we have $2L(v)\le\sum_i v_i+R\|v\|_{\R^k}$ by \eqref{eq:signbound}. Testing a feasible parent against the projections gives $v\cdot u\le L(v)$, so $v\cdot(2u-\one)\le R\|v\|_{\R^k}$. Take $v=(2u-\one)_+$, and then specialize to $u=a(d)$ for white noise. This proves both outer bounds.

For the Hausdorff assertion in white-noise coordinates one can move a point toward zero along its ray at cost at most $R-1$ to reach the smaller of two regions being compared, using the inner ball for the direction from $D_*$ to $\D$. In generalized coordinates the same argument shrinks the positive part of $2u-\one$, leaving coordinates below $1/2$ unchanged. The cost is at most $(R-1)/2$. Since $R-1\le(k-1)\eta/4$, the assertion follows. This completes the proof of Theorem~\ref{th:binary}.

\subsection{Order of the rounding error}
Already for two qubit measurements the linear scale in operator norm cannot be improved to a smaller asymptotic order. Take $A_1=Z$ and $A_2=tZ+\sqrt{1-t^2}X$ for $0<t<1$, with unit weights. Then
\[
 \|\{A_1,A_2\}\|=2t,\qquad
 L(w)-\lambda(w)=\tfrac12(\sqrt{2+2t}-\sqrt2).
\]
Indeed the two possible squared norms of signed sums are $2\pm2t$, with both spectral signs present. If exact anticommuting generators $B_1,B_2$ were within $\rho$ in operator norm, expanding the difference of the anticommutators gives $2t\le4\rho$. The excess is of order $t$ as $t\downarrow0$. This example concerns generator rounding. It makes no claim about the sharp constant in the compatibility inclusions.

\section{A dimension-free gap for three outcomes}\label{sec:ternary}
The rank gap of Corollary~\ref{cor:gap} can disappear as the dimension grows. There is a different obstruction with three outcomes. Here even a sequence of dimensions divisible by three cannot attain the root asymptotically.

\begin{theorem}\label{th:ternary}
Suppose $n=3$ and $k\ge3$. There is a number $c_k>0$ such that, for every strictly positive $w\in\Delta$ and every projective tuple in a von Neumann algebra with a faithful normal tracial state,
\begin{equation}\label{eq:uniform}
 L(w)\ge\lambda(w)+c_k\left(\min_i w_i\right)^{k+9}.
\end{equation}
In particular at unit weights the selected-sum minimum has a strictly positive gap above the polynomial lower bound, uniformly in dimension.
\end{theorem}

We do not optimize the power or give a numerical value for $c_k$. The statement concerns a maximum of selected norms. There are separate physical and sum-of-squares gap questions for triples and quadruples, discussed for example in the Omega Institute's notes \cite{contextual,four}. A physical lower bound above the polynomial value also forces a selected-norm gap via \eqref{eq:witness} with the actual maximum in place of $\lambda$. Here we work directly with the selected sums for arbitrary numbers of settings and unequal weights.

\subsection{An algebraic obstruction}
We first record the argument of Designolle and Farkas \cite[Theorem~5 and Appendix~B]{df} in a form that works inside any nonzero unital complex $C^*$-algebra. This level of generality will allow a passage to sequences in the next step. We include the corner identifications so that no finite-dimensional assumption on any auxiliary space is required.

\begin{lemma}\label{lem:nogo}
In a nonzero unital complex $C^*$-algebra, three rows of three projections summing to the unit in each row cannot satisfy all pair and triple cycle equations.
\end{lemma}
\begin{proof}
Write the three rows as $P_a,Q_b,R_c$ with labels $0,1,2$. For outcomes $P,Q$ of distinct rows, $\sqrt3\,PQ$ has initial projection $Q$ and final projection $P$ by the pair identities. In particular no outcome is zero. Put $e=Q_0$, let $\mathcal B=e\M e$ with $\M$ here denoting the given algebra, and write $I=e$ for the unit of $\mathcal B$. Define
\[
 A_a=\sqrt3\,P_a Q_0,\qquad B_b=\sqrt3\,Q_bP_0A_0 .
\]
These are partial isometries with initial projection $e$ and respective final projections $P_a,Q_b$. Directly $B_0=e$. The matrix representation $X\mapsto(A_a^*X A_{a'})_{a,a'}$ identifies the algebra with $M_3(\mathcal B)$, since $\sum A_aA_a^*=1$ and $A_a^*A_{a'}=\delta_{aa'}I$. The inverse sends a block matrix $(X_{aa'})$ to $\sum A_a X_{aa'} A_{a'}^*$.

Each block $M_{ab}=\sqrt3 A_a^*B_b$ is unitary in $\mathcal B$, by the two pair compressions. The first row and first column consist of $I$, by the definitions of $B_b$ and $A_a$. Moreover $MM^*=M^*M=3I_3$, where $I_3$ is the block identity, by completeness. The row and column sums away from the first are zero, so for $U=M_{11}$,
\[
 M=\begin{pmatrix}
 I&I&I\\
 I&U&-I-U\\
 I&-I-U&U
 \end{pmatrix}.
\]
Unitarity of $U$ and $-I-U$ gives $U+U^*=-I$, hence $U^2+U+I=0$, $U^*=U^2$ and $U^3=I$. Thus $M_{ab}=U^{ab}$ and $Q_b$ has block $(a,a')$ equal to $U^{(a-a')b}/3$.

Fix $R=R_0$. With $D=\sqrt3 R P_0 A_0$, the blocks $V_a=\sqrt3 A_a^*D$ are unitaries by the same argument, and $R$ has blocks $V_a V_{a'}^*/3$. For fixed $b$ conjugate both block matrices by the diagonal unitary with entries $U^{-ab}$. In these coordinates $Q_b$ has every block $I/3$, and $R$ has blocks $T_aT_{a'}^*/3$ where $T_a=U^{-ab}V_a$.

The equation $P_a(Q_bR+RQ_b)P_a=2P_a/9$ now says
\[
 \sum_{a'\ne a}(T_aT_{a'}^*+T_{a'}T_a^*)=0.
\]
The three sums are the pairwise sums of three self-adjoint elements. Subtracting the equations and using characteristic zero gives that all three elements vanish. Thus $T_aT_{a'}^*$ is skew-adjoint whenever $a\ne a'$.

Let $X=V_1V_0^*$, $Y=V_2V_0^*$, $Z=V_2V_1^*=YX^*$. Taking $b=0$ makes each skew-adjoint. Taking $b=1$ makes $U^2 X$, $UY$ and $UZU$ skew-adjoint. Combining gives
\[
 U^2 X=XU,\qquad UY=YU^2,\qquad UZU=U^2 ZU^2 .
\]
Taking adjoints in the first gives $X^*U=U^2X^*$. Consequently
\[
 UZ=YU^2X^*=YX^*U=ZU .
\]
It follows that $ZU^2=ZU^4=ZU$. Cancel the unitary $Z$ to get $U^2=U$, forcing $U=I$, contrary to $U^2+U+I=0$.
\end{proof}

\subsection{Passing from impossibility to a uniform residual}
\begin{lemma}\label{lem:resgap}
There is an absolute $\delta>0$ such that for every three-row, three-outcome tuple in the tracial setting of Theorem~\ref{th:ternary},
\[
 \max_{s,i,B:\ 1\le |B|\le2,\ i\notin B}\|E_{i,B}\|_2\ge\delta .
\]
\end{lemma}
\begin{proof}
Otherwise choose a sequence in algebras $(\M_j,\tau_j)$ for which all these norms tend to zero. In the $C^*$-algebra of uniformly bounded sequences, those with $\|X_j\|_{2,\tau_j}\to0$ form a norm-closed two-sided $*$-ideal. The two-sided property follows from the tracial multiplication inequalities, and closedness follows from $\|X_j\|_{2,\tau_j}\le\|X_j\|$. The ideal is proper since the unit sequence has constant $2$-norm one. In the quotient the nine sequences of projections satisfy the cycle equations exactly. Lemma~\ref{lem:nogo} forbids this. No trace or normality assertion about the quotient is needed.
\end{proof}

\subsection{Tracking the tested weights}
We retain powers of $m=\min_i w_i$ only for cycles using at most three settings. All implicit constants in this subsection depend only on $k$. Use $t=L(w)$ and $\epsilon=t-\lambda(w)$, so $1/k\le t\le1$. From \eqref{eq:start} we have $c_i\le n/w_i^2$, since the positive numbers $(\lambda(w)-x)^{-1}$ sum to $n/w_i$. Thus at size $k-1$, $D_T\le C\epsilon m^{-2}$ and $V_{i,T}\le C\epsilon m^{-3}$. Descending by \eqref{eq:prop} gives, for $j=|T|\le k-1$,
\[
 D_T\le C\epsilon m^{-(k+1-j)},\qquad
 V_{i,T}\le C\epsilon m^{-(k+2-j)} .
\]
Indeed each descent for $D$ costs at most $n/m$, and the last step for $V$ costs at most $n/m^2$ from the preceding $D$. Write $b=\sqrt\epsilon m^{-(k+1)/2}$. Individual compression errors \eqref{eq:comp} for $1\le |T|\le2$ are at most $Cb$.

When $A$ has size one, $R_A=H_A$ directly from the one-projection inverse. Multiplying the compressed word identity by $\mu_A(t)$, the coefficient of $E_{i,A}$ becomes $w_A t^{n-|A|-1}\ge m/k$ and $\mu_A(t)\le1$. Thus all pair errors are at most $Cb/m$.

For $|A|=2$ we require a bound on $\mu_A(R_A-H_A)$. With $j\in A$, $T=A-j$, $P=P_j$, $X=PR_TP$, the corner difference in the proof of \eqref{eq:RH} gives exactly
\begin{align*}
 &\mu_A PR_A-\mu_T P H_T\\
 &\hspace{5mm}=w_j\mu_T(P-w_jX)^{-1}(X-g_TP)P R_T .
\end{align*}
Here $\mu_T,\mu_A$ are evaluated at $t$. Since $A$ is proper, the inverse and $R_T$ have norms bounded by $C/m$ by \eqref{eq:gap} and the corner estimate. Also $|\mu_T|\le1$. The right side therefore has $2$-norm at most $Cb/m^2$. Sum with coefficients $w_j$ and divide by $t$ as in \eqref{eq:Hrec}. This proves
\[
 \|\mu_A(R_A-H_A)\|_2\le Cb/m^2 .
\]
Compress by any $P_i$ with $i\notin A$ and use the scalar mean and \eqref{eq:comp}. In the resulting triangular system multiplied by $\mu_A$, all coefficients are bounded in terms of $k$ because $t\ge1/k$. The singleton errors cost at most $Cb/m$ and the diagonal coefficient for $A$ is $w_A t^{3-2-1}\ge m^2$. We conclude
\[
 \max_{s,i,B:\ 1\le |B|\le2,\ i\notin B}
 \|E_{i,B}\|_2\le Cb/m^4
 =C\sqrt\epsilon\, m^{-(k+9)/2}.
\]
Apply Lemma~\ref{lem:resgap} to the first three settings and square. This proves Theorem~\ref{th:ternary}. The argument only uses the low levels of the word expansion even when $k$ is large.

\section{Three settings and the scope of sharpness}
For three settings and $n\ge3$, put $e_j$ for the elementary symmetric functions of the weights. After removing the power $t^{n-3}$ the root polynomial is
\[
 q(t)=t^3-e_1t^2+(1-1/n)e_2t
       -(1-1/n)(1-2/n)e_3 .
\]
At a nonzero nonnegative direction, differentiating the top root gives, for $\{i,j,\ell\}=\{1,2,3\}$,
\[
 \alpha_i=
 \frac{\lambda^2-(1-1/n)(v_j+v_\ell)\lambda
      +(1-1/n)(1-2/n)v_jv_\ell}
 {3\lambda^2-2e_1\lambda+(1-1/n)e_2} .
\]
This follows by cancelling the common power at the positive root. For three outcomes these expressions describe the scalar model, with the obstruction of Section~\ref{sec:ternary} to realizing equality in its norm bound. For four outcomes an exact model exists. We give the construction from the Hadamard--Clifford method of \cite[Theorem~7]{df} and verify the cycles to illustrate the distinction.

\subsection{A model with four outcomes}
Let $H$ be the sign matrix
\[
 \begin{pmatrix}
 1&1&1&1\\1&1&-1&-1\\1&-1&1&-1\\1&-1&-1&1
 \end{pmatrix}.
\]
Using the Pauli matrices of Section~\ref{sec:binary}, take $E_1=I$ and $E_{j+1}=\mathrm i A_j$ for $1\le j\le3$. These four unitaries satisfy $E_a^*E_b+E_b^*E_a=0$ and $E_a E_b^*+E_b E_a^*=0$ for $a\ne b$.

On the direct sum of four copies of $\C^2$ take $P_a$ to be the coordinate projections, and let $Q_b,R_c$ be the range projections of the column isometries
\[
 V_b=\tfrac12(H_{ab}I)_a,\qquad
 U_c=\tfrac12(H_{ac}E_a)_a .
\]
Orthogonality of the columns of $H$ gives complete projective rows. The overlaps with the first row give the pair equations immediately. For the other pair,
\[
 V_b^*U_c=\tfrac14\sum_a H_{ab}H_{ac}E_a .
\]
The product of this operator with its adjoint in either order is $I/4$, since the off-diagonal terms cancel in pairs. This gives the remaining pair equations.

At the coordinate corner $P_a$ the block of $Q_bR_c$ equals
\[
 \tfrac1{16}\sum_{a'}H_{ab}H_{a'b}H_{a'c}H_{ac}E_{a'}E_a^* .
\]
Adding its adjoint leaves $2I/16$, as required. For clarity, the other two cyclic starting points follow from a general observation. If three range isometries are denoted by $D_1,D_2,D_3$ and all pair equations hold, then $F_{ij}=\sqrt n D_i^*D_j$ are unitaries between their domains. The normalized cycle products $F_{12}F_{23}F_{31}$ and $F_{23}F_{31}F_{12}$ are conjugate by $F_{12}$. The relation prescribing the sum of a cycle and its adjoint is scalar on each domain and is preserved by this conjugacy. This proves all the equations.

\subsection{Equal and unequal amounts of noise}
For the exhibited tuple, every selected weighted spectrum consists of the roots of $t q(t)$, each counted twice with its multiplicity. At unit weights the cubic for $n=4$ becomes
\[
 q(1+x)=x^3-\tfrac34 x-\tfrac18 .
\]
The triple-angle identity gives $\lambda=1+\cos(\pi/9)$. Symmetry and Euler's formula give the common generalized visibility $\lambda/3$ and the white-noise visibility $(4\lambda/3-1)/3$. At unequal weights the three formulas for $\alpha_i$ above give the separate coordinates without diagonalizing any of the selected eight-by-eight matrices.

The earlier universal result in \cite{ganz} addresses how small the common generalized visibility can be across all measurements with these parameters. Our calculation concerns a specified tuple and an entire family of supporting directions. For general $k,n$, three distinct questions remain useful to separate. One can ask whether the cycle relations have a representation, whether the polynomial value is approached in selected norm, and whether a universal parent achieves the corresponding common visibility for all tuples. The ternary argument rules out the first two for $k\ge3$ in the tracial setting. The weighted witness and its matching parents solve the fixed-tuple region problem whenever the relations do hold.

\end{document}